%% file: V.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\numberwithin{equation}{section}
\title[First moments and CM supercongruences]{The first moment and CM supercongruences for a trinomial period of level six}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\subjclass[2020]{Primary 11F33, 11F67. Secondary 11B65, 14J28}
\keywords{Supercongruence, Hecke correspondence, first moment, complex multiplication, trinomial coefficient}
\begin{document}
\begin{abstract}
We study the finite sums attached to the point $9/7$ on a level-six
trinomial curve. Two block congruences hold for every offset, including
offsets with carries. The unweighted trace is controlled by the field
of discriminant $-8$. The first moment detects the character of
discriminant $-3$. The argument combines transverse period derivatives
with a trace on the modular correspondence. We compute the first
derivative of this trace at the supersingular crossing.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and inputs}\label{sec:setup}
Let $T_n(b,c)$ be the coefficient of $t^n$ in $(t^2+bt+c)^n$. Put
\[
 A_n=\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n},
 \quad W_n=(140n+39)A_n .
\]
For a prime $p\ge11$ write $\chi=(-3/p)$ and put $c_p=4a^2-2p$
if $p=a^2+2b^2$, and $c_p=0$ otherwise. Our starting example is
equation (8.3) of \cite{SL}, where the infinite sum was identified
numerically. The real proof in \cite{Real} fixes the branch and the
constant. Here all statements concern rational sums.
\begin{introtheorem}\label{ma}
For each such $p$,
$\sum_{j<p}A_j\equiv c_p$ and $\sum_{j<p}W_j\equiv39p\chi$
modulo $p^2$, starting at zero.
\end{introtheorem}
\begin{introtheorem}\label{mb}
For every integer $n\ge0$,
\[
 \sum_{j=0}^{p-1} A_{pn+j}\equiv c_p A_n,\qquad
 \sum_{j=0}^{p-1}W_{pn+j}\equiv p\chi W_n\pmod {p^2}.
\]
At split primes the weight $140n+39$ is unique up to a unit among
primitive linear weights with this second transfer factor.
\end{introtheorem}
Theorems~\ref{thm:n16ar} and \ref{thm:blocks} prove the assertions.
Section~\ref{sec:blocks} treats uniqueness and
Section~\ref{s:lower} extends the calculation to the three
indices inside the trinomials.
Our normalization of the modular curve agrees with \cite{SL}.
The first derivative in the argument below varies the base of the
series while all three trinomial pairs stay fixed.

\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[ext] (m) at (0,0) {Mirror coordinates\\\cite{Geom}, Theorem 7.4};
\node[ext] (b) at (5,0) {Digit expansion\\\cite{Digit}, Proposition 3.2};
\node[ext] (h) at (10,0) {Modular curves\\\cite{KM}, Chapter 13};
\node[base] (n) at (0,-1.9) {Normal matrix\\Proposition~\ref{prop:normal}};
\node[base] (c) at (5,-1.9) {Cusp congruence\\and its derivative};
\node[base] (e) at (10,-1.9) {Trace at a crossing\\equation~\eqref{eq:tracejet}};
\node[main] (a) at (2.5,-3.8) {Theorem~\ref{ma}\\the first block};
\node[main] (d) at (7.5,-3.8) {Theorem~\ref{mb}\\all offsets};
\foreach \i/\j in {m/n,m/c,b/c,h/e,c/e,n/a,c/a,e/d,a/d} \draw[arr] (\i)--(\j);
\draw[arr] (e.south west) to[bend left=6] (a.north east);
\end{tikzpicture}
\end{center}
The left side measures the derivative lost upon restricting to one
parameter. The right side transports the cusp identity without
dividing by a Hasse invariant at a supersingular point. This addresses
a difficulty for a direct application of modular supercongruences
as in \cite{Beu}. The method of distinguished lifts in \cite{BV}
motivates the choice of coordinate system.

\subsection{The period and its digit expansion}
Set $B=(3-x)(9+x)$, $z=x/[B(x+3)^4]$ and use the three pairs
$(1-x,1),(B,9B),(B,9B)$. With independent pairs $(b_i,c_i)$ put
$v=z\prod b_i$, $u_i=c_i/b_i^2$, $s_i/(1+s_i)^2=u_i$ and
$t=v/\prod_i(1+s_i)$. Then
\[
 f=\sum_{n\ge0}v^n\prod_i T_n(1,u_i)
 =\sum_{n\ge0}\sum_{0\le k_i\le n} t^n\prod_{i=1}^3\binom{n}{k_i}^2s_i^{k_i}.
\]
This follows by taking constant terms of $(1+r)^n(1+s_i/r)^n$.
Write $f_n$ for the $n$th summand including $t^n$, $a_n(x)$ for
its restriction and $F=\sum a_n$. For the harmonic numbers
$\mathcal H_n=\sum_{1\le j\le n}1/j$ form $g_i$ by inserting
$2(\mathcal H_{n-k_i}-\mathcal H_{k_i})$ and $g_v$ by inserting
$2\sum_i(\mathcal H_n-\mathcal H_{n-k_i})$ in the binomial sum.
Put $X=(t,s_1,s_2,s_3)$ and $q_j=X_j\exp(g_j/f)$ with index $v$
for $t$. These are the harmonic coordinates in \cite{Geom}.
For $H=\sum_{n<p}f_n$, $B_i$ the analogous truncations of $g_i$,
$D_i=X_i\partial_{X_i}$ and $Z=X^p$ the input from
\cite[Theorem A and Proposition 3.2]{Digit} is
\begin{equation}\label{eq:frob0}
 f(X)\equiv H f(Z)+p\sum_i B_i(D_i f)(Z),\quad
 H\equiv f(X)/f(Y),\quad Y_i=X_i^p(1+pB_i/H)\pmod {p^2}.
\end{equation}
Here $q(Y)=q(X)^p$ exactly. This is a formal identity in $t$
with polynomial coefficients in $s$. Its block version is used below.

Write $\eta_j=\eta(j\tau)$, $q=e^{2\pi i\tau}$,
$a=(\eta_1\eta_2/(\eta_3\eta_6))^4$ and
\[
 T=X_6=(a+81/a+14)^{-1}=R(x)=\frac{x^2}{(x+9)(5x+9)},\quad
 G_6=(1+4T)(1-32T).
\]
On the germ $x=9q^{1/2}+O(q)$ one has
$F=\rho Z_6$, where $\rho=(x+3)^2/\sqrt{(x+9)(5x+9)}$
and $Z_6=(q\,d\log T/dq)/\sqrt{G_6}$. By
\cite[Theorem 7.4]{Geom}, with $\zeta=e^{\pi i/3}$, one has
\[
 (q_1,q_2,q_3,q_v)=(\zeta^{-2},\zeta^{-1},\zeta^{-1},\zeta^2q^{1/2}).
\]
Raising the four entries to the $p$th power conjugates the chart
and sends $\tau$ to $p\tau$. The inverse substitution is integral
and unique, since all $q_j/X_j$ are $1+O(t)$ and the coefficients
are integral by \cite{Digit}. Conjugation leaves the rational
$x$-series unchanged. Consequently, writing $H_p$ for $H$ on the curve,
\[
 H_p(x(\tau))\equiv F(x(\tau))/F(x(p\tau))\pmod{p^2}.
\]
In the ambient system we also use the period vector
$f(1,t_0,t_1,t_2,t_3,t_0^2-\sum t_i^2)$ from
\cite[Proposition 7.3]{Geom}, with $t_j=\log q_j/(2\pi i)$
and $t_0=2t_v+\sum_{i=1}^3t_i$. The letter $t$ without a subscript
continues to denote the binomial parameter. On the line the moving
summand has rank three, contains the cusp cycle and is generated
in de Rham cohomology by the form and its first two derivatives
along the line by \cite[Theorem 5.1]{Geom}.
\section{The transverse derivative on VIII-6}\label{sec:normal}
For orientation, Men\dj{}u\v{s}i\'c's analytic evaluation N16 is
\[
 \sum_{n\ge0}(140n+39)\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n}
 =\frac{5750\sqrt3}{63\pi}.
\]
Its real period changes at $x=3/5$. Here we use only the cusp germs
and the finite rational sums. The congruence argument does not
continue an infinite series across that point.

Use $L=v\partial_v$ and $U=u_1\partial_{u_1}$ at fixed other
coordinates before restricting to the line, and $\theta=x\partial_x$
along the line. Denote the two rows in that order by subscripts $L,U$.
Put $C=27(x+3)(5x-3)(13x+9)$ and
\begin{align*}
 a_L&=-x^2(5x^3-3x^2+531x+891)/C,\\
 b_L&=(x-3)(x+9)(5x^2+36x+27)(x+3)/C,\\
 a_U&=x(55x^3+87x^2-2295x+729)/(2C),\\
 b_U&=-(x+9)(55x^2+81)(x+3)/(2C).
\end{align*}
Write $N_i=i-b_i\theta$ for $i=L,U$, interpreting the second term
as differentiation after restriction. On the symmetric subspace
$u_2=u_3$ take
\[
 l_0=2\log q_v+\sum_{j=1}^3\log q_j,\qquad
 l_+=\log q_1+\log q_2,\qquad l_-=\log q_1-2\log q_2.
\]
The logarithms are local. Let $d^2=(3-x)/(3(x+1))$, $d(0)=1$.
\begin{proposition}\label{prop:normal}
On the branch of \cite[Theorem 7.4]{Geom}, with $\sqrt{-3}=i\sqrt3$,
\begin{align}
 N_i f&=a_i F,\qquad N_i l_0=0,\notag\\
 F\,(N_i l_j)_{i=L,U;\ j=+,-}
 &=\sqrt{-3}\,P(x),\label{eq:normal}\\
 P(x)&=\frac{(x+3)^2}{9(13x+9)}
 \begin{pmatrix}
 -8x(2x+3)/(5x-3)&2xd\\
 (9-29x)/(5x-3)&(11x-9)d/(3-x)
 \end{pmatrix}.\notag
\end{align}
In particular
\[
 P^{-1}a=\binom{12x/(x+3)^3}{-x(x-3)/(6d(x+3)^2)} .
\]
\end{proposition}
\begin{proof}
We detail the finite differential certificate to specify how the
transverse solutions enter. It uses the order-eighteen system of \cite{Real}, which we describe explicitly. Take the three pairs of
Section~\ref{sec:setup}, and let $z=x/(B(x+3)^4)$. For indices
$i=0,1$ and $j=0,1,2$ take the product of three $T_n$ with the first
index lowered by $i$ and $j$ of the last two indices lowered by one,
times $z^n$. Sum with weights $1,n,n^2$ and concatenate in that
order to obtain a column $Y^{\rm mom}$ with $\theta Y^{\rm mom}=\mathcal M Y^{\rm mom}$.
The two equal factors are symmetrized. We number coordinates from
zero. Then $F=Y^{\rm mom}_0$, $L f=Y^{\rm mom}_6$ and $U f=(Y^{\rm mom}_6-(1-x)Y^{\rm mom}_9)/2$ by
homogeneity and $\partial_b T_n=nT_{n-1}$.

For the construction of this matrix temporarily write $Y$ for the
moment column, independently of the Frobenius substitution.
Write $r=x/[B(x+3)^4]$, $U_n(b,c)=(T_n,T_{n-1})^t$, $T_{-1}=0$. Put $\Delta=b^2-4c$, $\ell=\theta c/(2c)$ and $e=\theta b-b\ell$. Coefficient comparison in $(1-2bz+\Delta z^2)^{-1/2}$ and differentiation with respect to the parameters give
\[
 (n+1)U_{n+1}=
 \begin{pmatrix}(2n+1)b&-n\Delta\\ n+1&0\end{pmatrix}U_n,\quad
 \theta U_n=\begin{pmatrix}n\ell&ne\\-ne/\Delta&(n-1)\ell+(2n-1)be/\Delta\end{pmatrix}U_n.
\]
Use the three coordinates $(u^2,uv,v^2)^t$ for the symmetric square of $(u,v)^t$. Define
\[
 v_n=r^n U_n(1-x,1)\otimes\operatorname{Sym}^2 U_n(B,9B),\quad
 Y_i=\sum_{n\ge0} n^i v_n,\qquad Y=(Y_0^t,Y_1^t,Y_2^t)^t .
\]
The product rule and tensor multiplication define rational matrices by
\[
 \theta v_n=(L_0+nL_1)v_n,\qquad
 (n+1)^3v_{n+1}=\sum_{i=0}^3 n^i R_i v_n .
\]
Here the second equation includes one factor $r$ in each $R_i$. Sum it to obtain $Y_3=(I-R_3)^{-1}\sum_{i<3}R_iY_i$, since $R_3(0)=0$. Substitution into $\theta Y_i=L_0Y_i+L_1Y_{i+1}$ gives $\theta Y=\mathcal M Y$ over $\mathbb Q(x)$. The identities initially hold off matrix poles.

For clarity, the same row calculation applies to the period with
one factor replaced by the logarithmic solution $b^n e_n(c/b^2)$.
Here $e_n$ is defined by the recurrence and logarithm below. For the repeated factor average over both positions. One justification
uses degree $\nu=n+\delta$ with weight $z^\nu$ and moments $\nu^j$.
The two solutions are $\Delta^{\nu/2}P_\nu(b/\sqrt\Delta)$ and
$-2\Delta^{\nu/2}Q_\nu(b/\sqrt\Delta)$, $\Delta=b^2-4c$, continued
from the real Legendre branch. Their degree recurrence and derivative
are the same, including $\partial_b T_\nu=\nu T_{\nu-1}$ at fixed $c$.
These follow from the Legendre recurrence and
$(1-y^2)P_\nu'(y)=\nu(P_{\nu-1}-yP_\nu)$ and its $Q$ counterpart.
At degree $-1+\delta$ at most the single $Q$ factor has a simple
pole, by the recurrence at $\delta$. The shift in the third-moment
equation leaves only the initial term $\delta^3$ times the lowered
column, hence $O(\delta^2)$. Solving for the third moment and taking
constant Laurent coefficients of the entire weighted column,
including $z^\delta$, gives the same system. In particular
$\delta Q_{-1+\delta}$ contributes even in the limit. Unlowered
coordinates and the indicated first-moment rows have finite limits,
including the product of $\delta$ with the possible pole.
This argument works coefficientwise near $x=0$ allowing logarithms.

Let $r_i$ be the row for $(C/x)(i-a_i-b_i\theta)f$ and put
$\nabla r=\theta r+r\mathcal M$. The file \texttt{normal/normal.py}
eliminates the 18 entries from the seven rows $\nabla^k r_i$,
$0\le k\le6$, over $\mathbb Q(x)$, clears denominators and checks
$\sum_{k=0}^6 P_{ik}\nabla^k r_i=0$ in every column. For
$\mathcal D_i=\sum P_{ik}\theta^k$ the indicial polynomials up to
scale are
\[
 L:\ t^2(t-1)^2(t-2)(t-3),\qquad
 U:\ t(t+1)^2(t-1)^2(t-2).
\]
The same file checks $\mathcal D_i((C/x)P_{ij})=0$ in both columns,
using $(\theta d)/d=\theta(d^2)/(2d^2)$. The rational function identities include the last
display of the proposition by direct inversion.

The initial values can be checked without any logarithms. Put
$R_0=0$, $R_1=2$, and
$(n+1)R_{n+1}=(2n+1)bR_n-n\Delta R_{n-1}$ for $n\ge1$. Then
\[
 b^n e_n(c/b^2)=T_n(b,c)\log s+\sqrt\Delta\,R_n,\qquad
 c/b^2=s/(1+s)^2 .
\]
For $U$ on the first factor the regular part after removing the
logarithmic multiple and dividing by $\sqrt\Delta$ is
$n(R_n-bR_{n-1})/2$ for $n>0$ and $b/\Delta$ for $n=0$.
The latter uses $U\log s=b/\sqrt\Delta$. Along the curve $l_\pm$
are constant, so the residual on $f l_\pm$ equals $F N_i l_\pm$
once $N_if=a_iF$ has been checked. Subtracting the logarithmic
multiple uses just the preceding recurrence.
The file \texttt{normal/jets.py} verifies all six unscaled equalities
through degree five. After scaling by $C/x$ a discrepancy would
start at degree at least five, impossible by the indicated indicial
polynomials. This proves the two scalar and four matrix identities.

To see why no tangential logarithm is missing, the orthogonal
projection argument of \cite[Theorem 5.1]{Geom} applies to both
first derivatives. Their projections are $a_i\omega+b_i\nabla_\theta\omega$,
since the three period derivatives are independent over rational functions
and the torus belongs to the moving summand. Thus $\nabla_{N_i}\omega$
is orthogonal to $\nabla_\theta\omega$. In the coordinates of
\cite[Proposition 7.3]{Geom} the polar form is a multiple of
\[
 (p_f p'_D+p_D p'_f)/2-p_0 p'_0+\sum_{j=1}^3 p_j p'_j
\]
on $p=f(1,t,D(t))$, by the open image on the quadric.
On differentiation terms involving derivatives of $f$ cancel.
As $t_1,t_2,t_3$ are constant and $\theta t_0\ne0$, this gives
$N_i l_0=0$. More generally on every monomial curve the normal
derivative of $b_0t_0-\sum b_jt_j$ vanishes for its direction vector
$b$, whenever the projected derivative has had its tangential part
removed.
\end{proof}

\begin{corollary}\label{cor:weight}
Put $J_p=\sum_{n<p}n a_n(x)$, $\chi=(-3/p)$ in Legendre notation,
and $x_*=9/7$. For every prime $p\ge11$,
\[
 J_p(x_*)\equiv
 (a_L H_p+b_L\theta H_p)(x_*)-p\chi\,a_L(x_*)\pmod {p^2}.
\]
\end{corollary}
\begin{proof}
Apply $N_L$ to \eqref{eq:frob0} in the ambient variables and
then restrict. Equivalently, apply it to $H=f/f(Y)$ modulo $p^2$
and use the chain rule on the symmetric space. The coordinate
changes from $u,v$ to $s,t$ are regular at the initial point,
with only 2 and 3 needed in denominators. On the target chart put
$y=x(p\tau)$. The logarithmic differential of $Y$ in flat coordinates
is multiplication by $p$. By \eqref{eq:normal}, the image of
$N_L$ is the row of coefficients
\[
 p\frac{F(y)}{F(x)}\,
 P_{L,\bullet}(x)\big(\chi P(y)\big)^{-1}
\]
in the target basis $N_L,N_U$. Indeed the $l_0$ component is zero
and conjugating $\sqrt{-3}$ multiplies it by $\chi$. These two
directions span the required plane, as
$\det P=2x(x-1)(x+3)^4d/[9(x-3)(5x-3)(13x+9)]$.
Cancelling the two periods gives
\[
 J_p-a_LH_p-b_L\theta H_p
 \equiv -p\chi P_{L,\bullet}(x)P(y)^{-1}a(y)\pmod {p^2}.
\]
This identity was derived in Laurent series at zero. After removal of
$p$ on the right only reduction modulo $p$ matters, so $y=x^p$
and $d(y)=d(x)^p$ there. The resulting expression is rational in $x$,
since $d(x)/d(x)^p=(d^2)^{(1-p)/2}$. Hence the series identity
descends to a rational identity modulo $p^2$ after clearing denominators,
using the explicit formula for $P^{-1}a$. At $x_*$ one has $d^2=1/4$
and all those denominators are units. The product reduces to $a_L(x_*)$.
\end{proof}
\section{The two supercongruences at N16}\label{sec:trace}
Set
\[
 A_n=\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n},\quad
 c_p=\begin{cases}4a^2-2p,&p=a^2+2b^2,\\0,&(-2/p)=-1.\end{cases}
\]
For split primes the representation is unique up to signs by the
norm-Euclidean property of $\mathbb Z[\sqrt{-2}]$.
\begin{theorem}\label{thm:n16ar}
For primes $p\ge11$ one has
\[
 \boxed{\displaystyle\sum_{n=0}^{p-1} A_n\equiv c_p\pmod{p^2}},
 \qquad
 \boxed{\displaystyle\sum_{n=0}^{p-1}(140n+39)A_n
          \equiv 39p\left(\frac{-3}{p}\right)\pmod{p^2}}.
\]
At $p=7$ the two residues are $7$ and $28$ modulo $49$, respectively.
\end{theorem}

The first sum at a split prime is a square of a CM unit modulo $p^2$.
For the second sum the contribution at the supersingular point needs a
first derivative. The sign in that calculation is essential. We use
the modular method of comparing a truncated period with a Hecke
quotient, cf. F.~Beukers, \emph{Supercongruences using modular forms},
\href{https://arxiv.org/abs/2403.03301}{arXiv:2403.03301}. Here the
parameter is a substitution, the first moment is transverse and we
also need the crossing in the bad fibre of the correspondence.

\subsection{A rational bridge from level six to level two}
Put $w=(\eta_2/\eta_1)^{24}$, $k=\sqrt w$ with leading term $q^{1/2}$,
$r=\eta_2\eta_6^5/(\eta_1^5\eta_3)$ and
$E=q\,d\log w/dq=2E_2(2\tau)-E_2(\tau)$.
The eta criterion gives a simple zero of $r$ at infinity, a simple
pole at zero and no others on $X_0(6)$, so $r$ is a coordinate. Put
$B_0=72r^2+16r+1$, $C_0=216r^2+36r+1$. Then
\begin{align}
 w&=\frac{r(1+9r)^3}{1+8r},&
 T=X_6&=\frac{r(1+8r)(1+9r)}{B_0^2},&
 Z_6/E&=B_0/C_0 .\label{eq:bridge}
\end{align}
Indeed $1/a=r(1+8r)/(1+9r)$ with $a$ as in
Section~\ref{sec:setup}. Both this identity and the one for $w$
follow by comparing at zero through $r^8$ since the degrees on the
two sides are respectively two and four, by the cusp orders.
For the last identity square and use
$(d\log T/d\log w)^2/G_6(T)$, then take the cusp sign.
The two sheets are fixed by the formulas
\begin{align*}
 V&=\frac{k(1+8r)(1+6r)(1+12r)}{(1+9r)B_0^2},
 & x&=\frac{9T}{V-3T},\\
 M&=\frac{(x+3)^2 k(1+8r)}{x(1+9r)C_0},&
 F&=M E .
\end{align*}
Indeed $V^2=T(1+4T)$, $R(x)=T$ and $M=\rho B_0/C_0$ on the cusp
germ, where $\rho=(x+3)^2/\sqrt{(x+9)(5x+9)}$. The last equation
is an equality of modular germs. The real sum beyond the contact
need not equal this germ evaluated on its original sheet.

Work at either point
\[
 P_\pm:\quad w_0=1/64,\quad k=1/8,\quad r=(-2\pm\sqrt6)/36.
\]
The positive root is obtained at $\tau_0=i/\sqrt2$ by the eta
transformation $w(-1/(2\tau))=1/(4096w(\tau))$ and positivity.
Writing $\partial=w\,d/dw$, rational differentiation gives
\begin{equation}\label{eq:cmjet}
 (T,x,M)=(1/96,9/7,25/21),\quad
 \partial\log M=\pm\sqrt6/140,\quad
 \partial\log x=\pm4\sqrt6/21 .
\end{equation}
The code \texttt{rational.py} supplies exact series and field checks.
All parameters are regular here modulo $p\ge11$. Indeed $w-w_0$
has numerator $B_0(648r^2+72r-1)$ up to a constant and denominator
$64(1+8r)$. The two displayed roots stay simple and disjoint from
the roots of $B_0$ for these primes. The formulas or their norms
give units in the other denominators. In particular $w$ is a local
coordinate on every indicated sheet.

\subsection{Transporting the cusp identity}
We give the details of the integral models used here. The double
cover $k^2=w$ on $X_0(6)$ is a tame modular cover. On $\Gamma_0(2)$
the sign of $k$ at $\left(\begin{smallmatrix}a&b\\2c&d\end{smallmatrix}\right)$
is $(-1)^{b+c}$. This is a character, and its values on translation
and the Fricke conjugate of translation follow from the expansion of
$k$ and the Fricke formula. These parabolics generate projectively,
by the signature of $\Gamma_0(2)$. Thus we may use level $12$ to
rigidify. The character is unchanged by the conjugations for an odd
prime-to-six Hecke correspondence since on the common subgroup they
multiply or divide the off-diagonal entries by an odd integer.
In particular both $k(p\tau)$ and the $p$ other branches descend on
the correspondence over this cover. The smooth normalization of $k^2=w(r)$ has
geometrically irreducible reduction away from 6, as is also clear
from the equation for $w(r)$ with four distinct odd-order branch
points. We work away from cusps and add auxiliary prime-to-$p$ level
locally if needed. More precisely, with $H_0$ the sign kernel in
$\Gamma_0(6)$ and $g=\operatorname{diag}(p,1)$ we have
$H_0\cap g^{-1}H_0g=H_0\cap\Gamma_0(p)$ of index $p+1$,
since $\Gamma(12)$ surjects modulo $p$. Thus the correspondence is
the normalization of the pullback of the level-$6p$ curve by the
source. Away from the cusps this is an étale base change of the
rigidified model. The target square root extends by normality
wherever its square is a unit.

For each cyclic subgroup $C$ of order $p$, let $w_C,M_C$ denote the
target functions, and put
\[
 R_C=p\,\frac{d\log w}{d\log w_C},\qquad
 \mathcal T=M\sum_C R_C/M_C .
\]
This quotient of differentials is a function on the correspondence.
On the branch $\tau\mapsto p\tau$ it is $E(\tau)/E(p\tau)$.
On the other branches it is $p^2E(\tau)/E((\tau+j)/p)$.
The parameters at these latter cusps use the induced choice of $k$.
For instance one can take the $j$ even and distinct modulo $p$ because
the matrices $\left(\begin{smallmatrix}1&j\\0&p\end{smallmatrix}\right)$
are in the same double coset as $\operatorname{diag}(p,1)$ on the
sign kernel. To see this for $j=0$, choose $d$ with $pd\equiv1\bmod24$
and use the determinant-one matrix with top row $(p,(pd-1)/12)$
and bottom row $(12,d)$. Right multiplication by
$\operatorname{diag}(1,p)$ then permits left division by
$\operatorname{diag}(p,1)$ inside the sign kernel.
The cusp expansions of $E$ and $M$ are integral units. Therefore
the cusp congruence of Section~\ref{sec:setup} gives
\begin{equation}\label{eq:hecketrace}
 H_p\equiv\mathcal T\pmod {p^2}
\end{equation}
in the cusp expansion.

Here and below we use the Deligne--Rapoport description with auxiliary
level, as in N.~Katz and B.~Mazur, \emph{Arithmetic Moduli of Elliptic
Curves}, Chapters 5 and 13, in particular Theorem 13.4.6 and its
cyclic version. The source map is finite flat of degree $p+1$.
The two components in characteristic $p$ give Frobenius and its
transpose. At a supersingular point they cross transversely in a
regular surface, with completed strict local equation $ab=p$ over
the unramified base. The maps on the two components, up to level
identifications, are respectively the identity and Frobenius in
opposite order. At the given CM point $j=(1+256w)^3/w=8000$ is
distinct from $0,1728$ modulo $p\ge11$. The level cover is étale
there. The two possible reduced targets are the Frobenius and
inverse Frobenius images, with the scalar diamond operator on the
latter. Scalars preserve a cyclic level and the sign cover (invertible
scalars modulo four are $\pm1$). The points $P_\pm$ have residue
degree at most two, so both images are the same sheet modulo $p$.
Equivalently the branch $k_C$ on the first component reduces to $k^p$
by the cusp expansion, and on the transpose use the dual isogeny.
Thus all target $M_C$ are units on the fibre.

The ratios $R_C$ are regular there. On the ordinary component where
the target is a local coordinate, $d\log w/d\log w_C$ is divisible
by $p$ by inseparability of the source on that component. On the
other component the dual calculation gives a unit at ordinary
points. The pullback of the invariant differential by a $p$-isogeny
and by its dual have product $p$, and the one for the separable
map is a unit. More explicitly, if the isogeny pulls the target
differential back to $u$ times the source differential, the base
derivative is $u^2/p$ times a unit by Kodaira--Spencer (or compare
the two pairings with the Gauss--Manin derivative, using the degree
$p$ on the alternating form). Here $d\log w$ is itself a basis on
both discs. Hence $R_C$ is $(p/u)^2$ times a unit. Regularity at
the crossing also follows from the calculation below.

It follows by finite flat trace that $\mathcal T$ belongs to the
local ring at the reduced source point. So does $H_p$, directly
from its defining sum. The cusp congruence implies divisibility by
$p^2$ along the generic point of the irreducible special fibre. Clear denominators at the smooth cusp,
reduce the expansion as a rational function modulo $p$, then divide
by $p$ and repeat. Equivalently the valuation at this generic point
is the Gauss valuation of its expansion, using a smooth cusp with
parameter $q^{1/2}$ and the injection of the residual function field
into Laurent series. In the local ring at our point the quotient
by $p$ is a domain, so divisibility by $p$ at the generic point
implies divisibility there, twice in succession. This proves
\eqref{eq:hecketrace} in the local ring and also after applying
$\partial$. Pointwise integrality alone would not justify that step.

\subsection{The sign contributed by the crossing}
Write $\epsilon=(-2/p)$, $\sigma$ for arithmetic Frobenius on the
unramified coefficients, $P=P_+$ and $m=1/M$. The two assertions are
\begin{equation}\label{eq:tracejet}
 \mathcal T(P)\equiv c_p,\qquad
 \partial(\mathcal T/M)(P)\equiv
 \epsilon p\,\sigma((\partial m)(P))\pmod {p^2}.
\end{equation}
The CM order is $\mathbb Z[\sqrt{-2}]$ from the lattice at
$\tau_0$. By the ordinary and supersingular reduction criterion for
CM elliptic curves, the two cases correspond to $\epsilon=1,-1$.

In the ordinary case the whole noncanonical contribution vanishes
modulo $p^2$ even after differentiation. Indeed it is the finite
flat trace of an element of $p^2$ times the regular ring of that
part of the completed correspondence, by the preceding argument.
We differentiate the trace, avoiding division by $p$ on individual
ramified branches. The canonical kernel is the kernel of the CM
endomorphism $\pi$ of norm $p$ with $v_p(\pi)=1$, since the other
conjugate is separable on reduction. It preserves the distinguished
order-two subgroup, the kernel of $\sqrt{-2}$. Thus $w_C=w_0$.
The reduced target is $\sigma P$, so the simple-root assertion after
\eqref{eq:cmjet} gives exactly that lift at $w=w_0$, even when the
order-three subgroup changes. In particular $M_C=M$. At the fixed
level-two point the derivative of the isogeny on the modular parameter
is $\pi^2/p$, by the differential formula above with identical source
and target frames, or by differentiating its det-$p$ fractional
linear transformation. Thus $R_C=\bar\pi^2\equiv c_p\pmod {p^2}$.
The level-two Fricke involution acts as $w\mapsto w_0^2/w$ and
preserves the canonical kernel under transport by $\sqrt{-2}$.
It fixes the function $R_C$ on this local branch, reversing the
logarithmic derivative, so $\partial R_C=0$ there.
Now $R_C\partial\log w_C=p$ proves the jet formula.

In the supersingular case take $z=w/w_0-1$ and $z_C=w_C/w_0-1$.
In the completed ring $ab=p$ the two branch descriptions give
\[
 z=aU+b^p V,\qquad z_C=bU'+a^pV'
\]
with all four coefficients units. Indeed reduce separately modulo
$a$ and $b$ and absorb multiples of $ab$ in the linear terms.
For $\delta=a\partial_a-b\partial_b$ the reductions also give
$\delta\log w=aU_1$ and $\delta\log w_C=bV_1$ with units
$U_1,V_1$, since the derivative of the $p$th power vanishes on
the opposite branch. Consequently
\[
 R_C=a^2 U_1/V_1,\qquad \partial=\delta/(\delta\log w).
\]
Over $z=0$ the valuations of $a,b$ are $p/(p+1),1/(p+1)$.
Each $R_C$ has valuation $2p/(p+1)>1$, and the trace is unramified.
This proves the first assertion. For the derivative the leading terms
are
\[
 \delta R_C/R_C\equiv2,\qquad
 \delta\log w_C/z_C\equiv-1
 \quad\text{modulo the maximal ideal}.
\]
Using the defining identity for $R_C$ yields
\[
 z_C\partial R_C\equiv-2p,\qquad R_C\partial z_C\equiv p
 \quad\text{modulo terms of valuation strictly greater than one}.
\]
On the common target disc write
$m_C=m_0+m_1 z_C+O(z_C^2)$ with $m_1=\sigma((\partial m)(P))$.
The constant contribution to the derivative vanishes exactly since
the level-two trace $\sum_C R_C$ is invariant under Fricke by
permutation of the kernels, which reverses both logarithmic
differentials. Its derivative at $w_0$ is zero.
The higher terms have valuation strictly greater than one by the
two displayed estimates. The linear term contributes $-p m_1$
per branch to that precision. Summing $p+1$ branches and using
unramifiedness gives $-p m_1$ modulo $p^2$. This proves
\eqref{eq:tracejet}. Discarding the derivative of $R_C$ here would
give the opposite sign.

\begin{proof}[Completion of Theorem~\ref{thm:n16ar}]
At $x_*=9/7$ the two pairs scale by $7$ and $49/36$ to $(-2,49)$ and $(24,294)$. Moving the sign to the base gives $A_n$. Equations
\eqref{eq:hecketrace} and \eqref{eq:tracejet} give the first claim.
Write $\lambda=3/80$. By \eqref{eq:cmjet}, $\partial\log M/
\partial\log x=\lambda$ and $\sigma(\partial\log M)=(6/p)\partial\log M$
at $P$. Hence
\[
 (\theta H_p)(x_*)\equiv
 \lambda H_p(x_*)-p\lambda\,(-2/p)(6/p)
 =\lambda H_p(x_*)-p\lambda\,(-3/p)\pmod{p^2}.
\]
Finally $a_L(x_*)=-627/2450$ and $b_L(x_*)=-148/245$ give
$a_L+b_L\lambda=-39/140$. Corollary~\ref{cor:weight}
gives $140J_p+39H_p\equiv39p(-3/p)$ as asserted.
The exceptional prime follows by the seven terms themselves.
\end{proof}
\section{Transfer on aligned blocks of arbitrary index}\label{sec:blocks}
The calculation survives when one keeps the higher digits. This
strengthening uses all four coordinates even though the answer
involves a single integer $n$.

\begin{theorem}\label{thm:blocks}
For primes $p\ge11$, $n\ge0$, and $\chi=(-3/p)$,
\begin{align*}
 \sum_{j=0}^{p-1} A_{pn+j}
 &\equiv c_p A_n\pmod {p^2},\\
 \sum_{j=0}^{p-1}(140(pn+j)+39) A_{pn+j}
 &\equiv p\chi(140n+39) A_n\pmod {p^2}.
\end{align*}
The offset $n$ may itself contain any number of carries.
\end{theorem}

\begin{proof}
Let $G=f_n$ denote the $t$-homogeneous part of degree $n$ of $f$,
including $t^n$. Put $K=\sum_{j<p} f_{pn+j}$. For the moment all
quantities are in the ambient parameter space. In \eqref{eq:frob0}
keep only digit blocks with higher $t$-index $n$. The higher indices
of the other coordinates vary freely over the support of $G$.
The digit interpolation, including its double zeros, gives
\[
 K\equiv H G(Z)+p\sum_i B_i(D_iG)(Z)\equiv H G(Y)\pmod{p^2}.
\]
On the line we may therefore use the trace of Section~\ref{sec:trace}
with $m=1/M$ on the target replaced by $G/M$, that is,
$\mathcal T_G=M\sum_C R_C G_C/M_C$. Here $G$ restricted to
the line is exactly the rational function $a_n(x)$. Its denominators
are units at both reduced target points, independently of $n$,
and its expansion is integral at the cusp. The input at the source
is still $M$. In the ordinary calculation $G_C(P)=G(P)$, since
$x_C=x_*$. In the crossing calculation the constant part still
cancels and the first coefficient becomes $\sigma(\partial(G/M)(P))$.
Indeed $\partial(G/M)=(\partial\log x)(\theta G-\lambda G)/M$
at $P$. Using \eqref{eq:cmjet} gives, at $x_*$,
\begin{equation}\label{eq:blockslope}
 K\equiv c_p G,\qquad
 \theta K\equiv\lambda K+p\chi(\theta G-\lambda G)
 \pmod {p^2}.
\end{equation}
The second formula uses the fact that $G$ and $\theta G$ have
rational values there. As before $\lambda=3/80$.

Before restriction use
$N_LK\equiv (N_L H)G(Y)+H\,dG_Y(dY\,N_L)$.
The map of
normal directions in the proof of Corollary~\ref{cor:weight}
and $H F(y)/F(x)\equiv1\bmod p$ give
\[
 N_L K\equiv a_L K+
 p\chi P_{L,\bullet}(x)P(y)^{-1}
 \begin{pmatrix}(N_L-a_L)G\\(N_U-a_U)G\end{pmatrix}_{y}
 \pmod{p^2}.
\]
Here a zero-order term $a_i$ acts by multiplication.
The entries on the right reduce to rational functions after
$y=x^p$ as before. The normal matrix is invertible at the indicated
point even modulo $p$ since its determinant is $-125/1372$ for
$d=1/2$. The apparent denominator $1-x$ in rewriting $U$ is
also a unit there. Thus $N_L K\equiv a_L K+p\chi(N_L-a_L)G$ at
$x_*$. Adding $b_L$ times the derivative congruence in
\eqref{eq:blockslope} and using $LG=nG$ proves the weighted formula.
\end{proof}

\begin{corollary}
Put $W_n=(140n+39)A_n$. For integers $r\ge1$ and $h,m\ge0$,
\begin{align*}
 \sum_{n=p^rh}^{p^r(h+m)-1} A_n
 &\equiv c_p^r\sum_{n=h}^{h+m-1} A_n\pmod {p^2},\\
 \sum_{n=p^rh}^{p^r(h+m)-1} W_n
 &\equiv (p\chi)^r\sum_{n=h}^{h+m-1} W_n\pmod {p^2}.
\end{align*}
\end{corollary}
\begin{proof}
Partition into consecutive aligned blocks and iterate the theorem.
The modulus stays fixed. In particular the second congruence
gives divisibility by $p^2$ from the second step onward.
\end{proof}

\paragraph{What this does and does not predict.}
For the first block at $p=11$ the residues of the two sums modulo
$1331$ are $619$ and $1265$. The proposed lifts with unchanged
right sides would be $14$ and $902$. Thus a higher precision theorem
would have to account for correction terms. The two block identities
also give a direct test of the chosen weight. For constants $a,b$ the
sum of $(ak+b)A_k$ over $pn\le k<p(n+1)$ equals, modulo $p^2$,
\[
 \big[p\chi a(n+39/140)+c_p(b-39a/140)\big]A_n.
\]
At a split prime $c_p$ is a unit. Consequently, up to multiplication
by a unit, $140n+39$ is the unique primitive linear weight modulo
$p^2$ whose block map is multiplication by $p\chi$ on every block.
Indeed the first block forces $(c_p-p\chi)(b-39a/140)=0$.
At inert primes the same condition only determines the slope ratio
modulo $p$.

\input{lower}
\par\smallskip\noindent\textbf{Open question.}\enspace What are the correction terms for the next digit of
the weighted block at split and inert primes? The first-block
test constrains a candidate weight. It gives no extrapolation
of the block eigenvalue to higher precision.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/V/}. The principal entry points are \path{Code/V/code/CPU.cpp}, \path{Code/V/code/blocks.py}, \path{Code/V/code/gpu.py}, \path{Code/V/code/normal/jets.py}, \path{Code/V/code/normal/normal.py}, \path{Code/V/code/normal/system.py}, \path{Code/V/code/rational.py}, \path{Code/V/code/verify.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines grid in the Supercongruences Atlas} records numerical values on the original real branches. The point N16 on the second component lies outside that grid. The local checks are separate from the numerical catalogue.

The residual system and analytic value of N16 originate in the work
of Men\dj{}u\v{s}i\'c \cite{Real}. The additional entries in the normal
matrix and the two trace derivatives are needed for the arithmetic.
Compare \cite{Bab,Cal} for Ramanujan--Sato congruences and Domb
numbers and the earlier block studies
\href{https://hexagonmath.org/2612.00907v1}{2612.00907v1} and
\href{https://hexagonmath.org/2612.09033v1}{2612.09033v1}.
The modulus here is fixed even when the blocks are iterated.
Formula \eqref{eq:tracejet} at a crossing is essential already for
the first weighted block. In particular the disappearance of the
unweighted trace modulo $p^2$ does not force its derivative to vanish.

\subsection*{Code and reproducibility}
In the accompanying code directory run \texttt{rational.py} to
reconstruct the rational functions and the two CM jets. In
\texttt{normal} run \texttt{normal.py} and \texttt{jets.py} to
check the differential certificates with Python, SymPy and
python-flint. The C++ program \texttt{CPU.cpp} outputs all first
blocks for primes $7\le p\le65000$ modulo $p^2$ and up to 1621
modulo $p^3$. Its output agrees byte for byte with
\texttt{N16\_R2.csv}. Running \texttt{verify.py} compares these 6490
and 254 rows with the saved hashes from two GeForce RTX 3050
calculations using \texttt{gpu.py} and PrimeLabCUDA 2.0.0.
The latter used $n!T_n$ with common denominators. The CPU uses
the unscaled recurrence with modular inverses. The second receipt is stored in \texttt{cuda\_R3.json}. Independent integer calculations
in \texttt{blocks.py} check twelve blocks at each of 67 primes.
The finite sweeps are regression tests. The two differential identities
depend on exact polynomial and initial-value computations.

\section*{Preparation and review}
OpenAI ChatGPT and Codex assisted with mathematical development,
exposition and computational checks. The authors' independent verification of the mathematical arguments is pending.

\end{document}

%% file: lower.tex
\subsection{The three lower first moments}\label{s:lower}
The second row of the normal matrix also detects how often a
quadratic term is paired with a constant term in each factor.
For a weight $g$ let $A_n[g]$ be the expression for $A_n$ with
each $T_n(b_i,c_i)$ expanded as
\[
 \sum_{0\le 2j_i\le n}\binom n{2j_i}\binom{2j_i}{j_i}
                  b_i^{n-2j_i}c_i^{j_i}
\]
and the product summand multiplied by $g(n,j_1,j_2,j_3)$.
Thus $A_n[1]=A_n$.

\begin{proposition}\label{p:lower}
Each of the weights
\[
 80j_1+11,\qquad 1000j_2+141,\qquad 1000j_3+141
\]
satisfies
\[
 \sum_{a=0}^{p-1} A_{pn+a}[g]\equiv p\chi A_n[g]\pmod{p^2}
\]
for all $n\ge0$ and $p\ge11$.
\end{proposition}
\begin{proof}
Use $U_i=u_i\partial_{u_i}$ at fixed $v$ and other $u$'s.
Then $U_i f_n$ at our point is $A_n[j_i]$, since $T_n(1,u_i)$
has exponent $j_i$. In the notation of Theorem~\ref{thm:blocks}
set
\[
 \mathcal R(D)=(D K)(x_*)-p\chi(DG)(x_*),\qquad
 R=K(x_*)-p\chi G(x_*).
\]
The proof there gives
$\mathcal R(\theta)\equiv\lambda R$ and
$\mathcal R(N_L)\equiv a_LR$. For $N_U$ the same matrix calculation
multiplies the column of target derivatives by
$P_{U,\bullet}(x_*)P(x_*)^{-1}=(0,1)$. Both rows are regular
and the determinant is a unit, so $\mathcal R(N_U)\equiv a_U R$.
All congruences here are modulo $p^2$. Hence
\[
 \mathcal R(L)\equiv -\tfrac{39}{140}R,\qquad
 \mathcal R(U_1)\equiv (a_U+b_U\lambda)R=-\tfrac{11}{80}R,
\]
using $a_U=-173/1400$ and $b_U=-13/35$ at $x_*$.
Logarithmically differentiating $v=x(1-x)B/(x+3)^4$,
$u_1=(1-x)^{-2}$ and $u_2=u_3=9/B$ gives at this point
\[
 \theta=\tfrac{147}{40}L-9U_1+\tfrac58(U_2+U_3).
\]
The repeated factors give equal derivatives of both $K$ and $G$.
Thus
\[
 \mathcal R(U_2)=\mathcal R(U_3)\equiv
 \tfrac45\left(\tfrac3{80}+\tfrac{147}{40}\tfrac{39}{140}
                        -9\tfrac{11}{80}\right)R
 =-\tfrac{141}{1000}R .
\]
Clearing the unit denominators yields the assertions.
\end{proof}

The uniqueness in Theorem~\ref{mb} concerns weights in $n$ alone.
For $g=a n+\sum b_i j_i+c$ with integral $p$-adic coefficients,
subtract the four centered linear terms. The residual constant is
\[
 c-\tfrac{39}{140}a-\tfrac{11}{80}b_1
                       -\tfrac{141}{1000}(b_2+b_3).
\]
Multiplication of this constant by $c_p-p\chi$ must vanish modulo
$p^2$, by the first block and $A_0=1$. This is sufficient
by Theorem~\ref{thm:blocks}. Thus the constant must vanish modulo
$p^2$ at a split prime and modulo $p$ at an inert prime.
Increasing the precision at each new digit requires further
information on the transfer kernel, as in the companion work
on higher supercongruences.

%% file: V.bbl
\begin{thebibliography}{99}
\bibitem{SL} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, \emph{Seven lines of trinomial series for $1/\pi$ and their Ramanujan--Sato evaluations}, \href{https://hexagonmath.org/2612.09664v1}{HexagonMath 2612.09664v1} (2026).
\bibitem{Real} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, \emph{First-moment corrections and CM evaluations on seven real families of trinomial series}, companion draft (2026).
\bibitem{Geom} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya, \emph{Trinomial K3 surfaces and mirror coordinates}, companion draft (2026).
\bibitem{Digit} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, \emph{Excellent Frobenius lifts for multivariate binomial periods}, companion draft (2026).
\bibitem{KM} N.~Katz and B.~Mazur, \emph{Arithmetic Moduli of Elliptic Curves}, Annals of Mathematics Studies \textbf{108}, Princeton University Press, 1985.
\bibitem{Beu} F.~Beukers, \emph{Supercongruences using modular forms}, \href{https://arxiv.org/abs/2403.03301}{arXiv:2403.03301}.
\bibitem{BV} F.~Beukers and M.~Vlasenko, \emph{Dwork crystals III}, \href{https://arxiv.org/abs/2105.14841}{arXiv:2105.14841}.
\bibitem{Bab} A.~Babei, M.~Roy, H.~Swisher, B.~Tobin and F.-T.~Tu,
\emph{Supercongruences arising from Ramanujan--Sato series},
\href{https://arxiv.org/abs/2408.08844}{arXiv:2408.08844}.
\bibitem{Cal} K.~Calderon, \emph{Supercongruences for Domb numbers},
\href{https://arxiv.org/abs/2610.04772}{arXiv:2610.04772}.
\end{thebibliography}
